\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}

\title[Endpoint Sobolev regularity of the uncentered maximal operator]{Endpoint Sobolev regularity of the uncentered\\ Hardy--Littlewood maximal operator}
\hypersetup{pdftitle={Endpoint Sobolev Regularity of the Uncentered Hardy-Littlewood Maximal Operator},
pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
pdfkeywords={Hardy-Littlewood maximal operator, bounded variation, Sobolev spaces, aperture}}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathcal N}
\newcommand{\V}{\mathcal V}
\newcommand{\F}{\mathcal F}
\newcommand{\PP}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\tv}[1]{\|#1\|_{\mathrm{TV}}}

\DeclareMathOperator*{\esssup}{ess\,sup}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\begin{document}
\begin{abstract}
We answer the uncentered case of Carneiro's Question~1 by proving that
the Hardy--Littlewood maximal operator $M$ over uncentered Euclidean balls
satisfies $\|\nabla Mf\|_1\le C_d\|\nabla f\|_1$ for every
$f\in W^{1,1}(\R^d)$ and every $d\ge2$.
\end{abstract}
\maketitle

\section{Introduction}
For a locally integrable function $g$ write
\[
 A_r g(c)=\frac{1}{\omega_d r^d}\int_{B(c,r)}g(y)\,dy,
 \qquad \omega_d=|B(0,1)|.
\]
Given an aperture $\alpha\ge0$, set
\[
 M_\alpha f(x)=\sup_{r>0,\ |c-x|\le\alpha r} A_r|f|(c).
\]
The choice $\alpha=1$ gives the uncentered Hardy--Littlewood maximal
function. A center with $|c-x|=r$ can be approached from the interior
of $B(x,r)$ without changing the limiting average. The choice $\alpha=0$
gives the centered maximal function.

The endpoint question concerns the gradient. For example, if $f$ has
positive absolute integral on a fixed ball, then $M_\alpha f(x)$ is
bounded below by a positive multiple of $|x|^{-d}$ for all sufficiently
large $|x|$. Even a smooth compactly supported input can therefore have
a nonintegrable maximal function. At the level of derivatives, estimating
each translated average separately leads to $M_\alpha(|\nabla f|)$,
whose weak $L^1$ bound leaves precisely this integrability issue.

\begin{theorem}\label{ball}
Let $d\ge2$ and $0<a\le A<\infty$. For every $\alpha\in[a,A]$ and
$f\in W^{1,1}(\R^d)$ we have $M_\alpha f\in W^{1,1}_{\rm loc}(\R^d)$ and
\begin{equation}\label{main}
 \|\nabla M_\alpha f\|_1\le C(d,a,A)\|\nabla f\|_1.
\end{equation}
For $f\in BV(\R^d)$ we have
$|D M_\alpha f|(\R^d)\le C(d,a,A)|Df|(\R^d)$.
\end{theorem}

\begin{theorem}\label{cont}
Let $d\ge2$, $q_d=d/(d-1)$, and suppose that $f_j\to f$ in
$W^{1,1}(\R^d)$ and $\alpha_j\to\alpha$ with all apertures positive.
Then
\[
 \|M_{\alpha_j}f_j-M_\alpha f\|_{q_d}
 +\|\nabla M_{\alpha_j}f_j-\nabla M_\alpha f\|_1\longrightarrow0.
\]
\end{theorem}

In particular one may approach the uncentered operator from either
side of aperture one. The freedom to move the center plays a role
even when the aperture is small. It forces the input gradient to
vanish almost everywhere on the set where the maximal function agrees
with the absolute value of the input.

\subsection{Background}
Haj{\l}asz and Onninen \cite[Question~1]{HO} asked for an endpoint
gradient estimate for the centered maximal operator. Carneiro
\cite[Question~1]{C} formulated the problem for both the centered and
uncentered operators. Theorem~\ref{ball} addresses the uncentered
question in dimensions $d\ge2$. For the one-dimensional theory,
including the uncentered estimate of Tanaka, see \cite[Section~3]{C}.

In higher dimensions Weigt obtained the variation inequality for
uncentered ball averages of characteristic functions of sets of
finite perimeter \cite{W1} and for general inputs with uncentered
cubes \cite{W2}. The tiling hypothesis in the latter argument excludes
the family of Euclidean balls. Passing from characteristic functions
to general inputs also presents a difficulty. Integrating maximal
functions of superlevel sets gives a pointwise majorant, and such
an inequality alone gives no comparison of variations.

Our proof builds on the scalar refinement and direction histories
introduced in the centered disk argument of OpenAI \cite{O} and
developed in arbitrary dimension by Long \cite[Appendices A--C]{L}.
Long's centered theorem covers, in particular, Euclidean balls
\cite[Corollary~1.3]{L}. We give the details of the multiscale
argument used here. The estimate for centered balls is not an input
to the proof of \eqref{main}.

\subsection{How the center enters the argument}
Fix a scale and suppose that the input is increasing along directions
in a cone, up to signed errors with small supports and zero mass.
To compare maximal values at $x$ and $x+tw$, move each admissible
center along a family of segments. The velocities can be chosen in
the cone while keeping the endpoint admissible. Averaging over these
velocities smooths the kernel integrated along the segments, so that
an error of relative diameter $h$ contributes only $O(\sqrt h)$ times
its mass.

A bound on drops of the maximal function does not by itself control
its total decrease. For the missing step, consider two nearby points
on a line where the derivative is sufficiently negative. The earlier
point lies in the region of admissibility of an average maximizing at
the later one. The maximal values on this subset of the line are
therefore ordered. Section~\ref{single} uses this order to control the
part of the gradient outside a forward cone.

Sections~\ref{hist} and~\ref{sum} choose directions across scales and
sum the resulting estimates. The part inside the cone is handled by
integration by parts applied to successive increments of a maximum.
Section~\ref{limit} passes to $BV$ inputs. Section~\ref{joint} uses
the local form of the estimate to exclude concentration of gradients,
and Section~\ref{apps} gives examples with rough averaging densities.

\setcounter{tocdepth}{1}\tableofcontents

\section{Preliminaries and the general theorem}\label{general}
Throughout, $d\ge2$. We use $BV(\R^d)$ for integrable functions
whose distributional derivative is a finite vector measure. We write
$D^s$ for its singular part relative to Lebesgue measure. We use the
same notation for locally integrable outputs of finite total variation.
For basic facts about $BV$ functions we refer to \cite{AFP}.
Cubes have sides parallel to the axes, and $tQ$ denotes concentric
dilation. Norms on vectors are Euclidean unless indicated otherwise.

Let $\F$ be a nonempty family of pairs $(L,\kappa)$. The set $L$ is a
closed convex body contained in the closed unit ball and containing a
ball of radius $\rho_0>0$. The function $\kappa$ is supported in the
closed unit ball, $0\le\kappa\le B$ almost everywhere, and
$\int\kappa=1$. We require a unique inward unit normal $N_L(b)$ at
each $b\in\partial L$. Put
\[
 a_d=\frac1{16d},\qquad \eta_d=\frac{a_d}{16\sqrt d}.
\]
Assume that some $\delta>0$ works for the whole family in the implication
\begin{equation}\label{segment}
 |w|=1,\quad N_L(b)\cdot w\le-\eta_d
 \quad\Longrightarrow\quad b-[0,\delta]w\subset L.
\end{equation}
We call $d,B,\rho_0,\delta$ the structural parameters. The constants
in $\lesssim$ may depend on these parameters.

For a nonempty interval $I\subset(0,\infty)$ and real $g$ define
\begin{equation}\label{signed}
 S_Ig(x)=\sup_{\substack{r\in I,\ (L,\kappa)\in\F\\ b\in L}}
                 \int g(x+r(u-b))\kappa(u)\,du .
\end{equation}
Thus the same average centered at $c$ is available at every point of
$c+rL$. Its density can be prescribed independently of $L$.
For $g\in L^1$, translation continuity gives a continuous function of
$x$ for each fixed choice of parameters. Hence even an uncountable
supremum is lower semicontinuous. The signed convention gives
$S_I(g+m)=S_Ig+m$ for constants $m$, a useful identity for localization.

\Needspace{12\baselineskip}
\begin{theorem}\label{bv}
For every family as above, every nonempty interval $I\subset(0,\infty)$
and every $g\in BV(\R^d)$,
\begin{align}
 \|S_Ig\|_{q_d}&\le C\|g\|_{q_d},&
 |DS_Ig|(\R^d)&\le C|Dg|(\R^d),\label{global}\\
 |D^sS_Ig|&\le C|D^sg| \quad\text{as measures}.\label{singular}
\end{align}
For every open cube $Q$ with $\sup I\le\ell(Q)/4$,
\begin{equation}\label{local}
 |DS_Ig|(Q)\le C|Dg|(3Q).
\end{equation}
The constant depends only on the structural parameters.
\end{theorem}

The first estimate follows immediately from
\begin{equation}\label{dom}
 |S_Ig|\le 2^d\omega_d B M_0g
\end{equation}
and the strong maximal inequality. The Sobolev inequality gives
$g\in L^{q_d}$. We turn to the derivative estimates.

\section{One-sided estimates at a single scale}\label{single}
Let $\F$ be finite, $g\in C_c^\infty(\R^d)$ real, and $G=S_Jg$ for
a nonempty compact $J\subset[s,2s]$. The formula \eqref{signed}
also defines $S_J$ for such a set. Let $Q$ have side $s$ and set
$\Omega=Q+(-10s,10s)^d$. For a unit vector $n$, choose an orthonormal
basis $u_1,\ldots,u_{d-1}$ of $n^\perp$ and put
\[
 \V_n=\{n\}\cup\{n+u_i,n-u_i:1\le i<d\}.
\]

\begin{lemma}\label{drop}
Suppose that for each $v\in\V_n$ we have a finite decomposition on
$\Omega$,
\[
 (v\cdot\nabla g)\,dx=\sigma_v+\sum_j\beta_{vj},\qquad \sigma_v\ge0.
\]
Each $\beta_{vj}$ is a finite signed measure on $\R^d$ with a number
$0<h_{vj}\le1$. If $h_{vj}<1$, assume that its total mass is zero and
its support has diameter at most $2\sqrt d\,s h_{vj}$. Write
$D_n=\sum_{v,j}\sqrt{h_{vj}}\,\tv{\beta_{vj}}$.
With $\gamma=\eta_d$ we have
\begin{equation}\label{reverse}
 \int_{Q\cap\{n\cdot\nabla G\le\gamma|\nabla G|\}}|\nabla G|
 \le C(d,\rho_0,\delta) B D_n .
\end{equation}
\end{lemma}

\begin{proof}
By dilation we take $s=1$. Both sides scale as a derivative integrated
over a $d$-dimensional region. Write $A(c,r,\kappa)=\int g(c+ru)\kappa(u)\,du$.

\smallskip\noindent\emph{Moving the center.}
We first show that for $|w|=1$, $|w-n|\le a_d$, $0<t\le1$ and
$x,x+tw\in Q$,
\begin{equation}\label{fall}
 G(x)-G(x+tw)\le C(d,\rho_0)B D_n .
\end{equation}
Fix any average available at $x=c+rb$. Choose a smooth probability
density $\psi$ supported in the concentric half of an interior ball
of radius $\rho_0$ in $L$, by rescaling a fixed bump. Set
$\eps=a_d/4$ and $v_z=w+\eps(b-z)$. The center $c+tv_z$ is admissible
at the new point since
\[
 x+tw-(c+tv_z)=r\big[(1-t\eps/r)b+(t\eps/r)z\big]\in rL.
\]
Write $v_z=\sum_{v\in\V_n}a_v(z)v$ using
\[
 a_n(z)=n\cdot v_z-\tfrac12,\qquad
 a_{n\pm u_i}(z)=\frac1{4(d-1)}\pm\frac{u_i\cdot v_z}{2}.
\]
All coefficients are nonnegative on $\supp\psi$ because
$|v_z-n|\le3a_d/2$. Integrate along the segment of centers and average
in $z$ to get
\[
 G(x+tw)-A(c,r,\kappa)
 \ge\sum_{v\in\V_n}\int T_v(y)\,v\cdot\nabla g(y)\,dy,
\]
where
\[
 T_v(y)=\int_0^t\int\psi(z)a_v(z)r^{-d}
       \kappa\big((y-c-\lambda v_z)/r\big)\,dz\,d\lambda .
\]
These weights are nonnegative, bounded by $CB$, and supported strictly
inside $\Omega$. For $\lambda>0$ the pushforward of
$\psi a_v\,dz$ by $z\mapsto\lambda v_z$ has a smooth density with
$L^1$ norm at most $C$ and gradient norm at most $C/\lambda$ in $L^1$.
Translating this density in the convolution gives
\[
 |T_v(y+h)-T_v(y)|\le CB\int_0^1\min(1,|h|/\lambda)\,d\lambda
 \le CB |h|^{1/2}.
\]
In particular we have continuous representatives for pairing with
measures. Discard the positive part $\sigma_v$. For $h_{vj}<1$ subtract
the value of $T_v$ at one point of the support of $\beta_{vj}$ before
integrating. For $h_{vj}=1$ use the uniform bound. This proves
\eqref{fall} upon taking the supremum over the original averages.

\smallskip\noindent\emph{Ordering the values on a line.}
The function $G$ is Lipschitz with constant at most $\|\nabla g\|_\infty$.
At a differentiability point $x$ with $p=\nabla G(x)\ne0$, compactness
gives a maximizing average. For every $y\in c+rL$ this average remains
available along $[x,y]$, so $p\cdot(y-x)\ge0$. Thus $x=c+rb$ with
$b\in\partial L$ and $p/|p|=N_L(b)$.

Consider the directions $n$ and the normalizations of
$n\pm(a_d/2)u_i$. All lie within $a_d$ of $n$. Whenever
$n\cdot p\le\gamma|p|$, one of them satisfies $w\cdot p\le-\eta_d|p|$.
Indeed, if $n$ fails, then $|n\cdot p|\le\eta_d|p|$ and some tangential
coordinate has magnitude at least $|p|/(2\sqrt d)$. Take the opposite
sign for that coordinate.

Fix such a direction $w$ and divide each chord of $Q$ parallel to $w$
into at most $1+\lceil\sqrt d/\min(1,\delta)\rceil$ intervals of length
at most $\min(1,\delta)$. In one interval let $E$ consist of the
differentiability points with $w\cdot p\le-\eta_d|p|$ and $p\ne0$.
For $x_1,x_2\in E$ with $x_2=x_1+tw$, $t>0$, condition \eqref{segment}
at $x_2$ puts $x_1$ inside its maximizing body, since $t/r\le\delta$.
Consequently
\[
 0\le G(x_1)-G(x_2)\le CB D_n .
\]
Extend the restriction of $G$ to $\overline E$ by linear interpolation
on gaps and by constants beyond the extremes, omitting empty sets.
The extension is nonincreasing and Lipschitz. Its derivative agrees
with $\partial_wG$ at almost every point of $E$ by one-dimensional
locality. Its range has length at most $CB D_n$. Hence
\[
 \int_E|\nabla G|\,d\mathcal H^1
 \le\eta_d^{-1}\int_E|\partial_w G|\,d\mathcal H^1\le CB D_n .
\]
Integrating over the transverse hyperplane and summing over the finite
set of directions proves \eqref{reverse}.
\end{proof}

\section{Directional weights}\label{hist}
We now construct the spatially varying directions used to sum
Lemma~\ref{drop}. We follow the direction-history method of
\cite{O,L}, in particular \cite[Proposition~B.3]{L}. We give a
version for consecutive scales with a common endpoint between
successive radius intervals. This allows us to use only the transition
derivatives through the current scale.

\subsection{Refinement of a vector measure}
Fix a compactly supported finite vector measure $\mu$, $V=\tv{\mu}$,
and $N$ scales $s_k=2^{-k}$, $1\le k\le N$. Points in
$\PP_k=s_k\mathbb Z^d$ carry their level as part of the index. For
$p\in\PP_k$ let
\[
 Q_p=p+[0,s_k)^d,\quad
 \phi_p(x)=\prod_{i=1}^d(1-|x_i-p_i|/s_k)_+,\quad
 m_p=\int\phi_p\,d\mu=a_p\theta_p,
\]
where $a_p=|m_p|$ and $\theta_p$ is a unit vector chosen arbitrarily
when $a_p=0$. For $q\in\PP_l$, $l\ge k$, set $\lambda_{pq}=\phi_p(q)$.
Multilinear interpolation on the fine cells gives
\[
 \phi_p=\sum_{q\in\PP_l}\lambda_{pq}\phi_q,\qquad
 \sum_{p\in\PP_k}\lambda_{pq}=1.
\]
The coefficients compose through intermediate levels. Positive
coefficients imply $\supp\phi_q\subset\supp\phi_p$ by grid alignment.
In particular $A_k=\sum_{p\in\PP_k}a_p$ increases with $k$ and is at
most $V$. Taking the scalar product of the refinement identity for
$m_p$ with $\theta_p$ gives
\begin{equation}\label{defect}
 \sum_{q\in\PP_l}\lambda_{pq}a_q-a_p
 =\tfrac12\sum_{q\in\PP_l}\lambda_{pq}a_q|\theta_q-\theta_p|^2.
\end{equation}

\subsection{The choice of directions}
Put $\tau=1/40$ and fix a finite $\tau/16$-net $\N$ on the unit sphere
of cardinality bounded in terms of $d$. At each $x$ we shall use a
Markov chain $n_1,\dots,n_N$ in $\N$ starting from a fixed initial state
$n_0$. Write $\pi_k(x;n,n')$ for its transition probabilities and
$\zeta_k(x,n)$ for its marginals. Put $R_1=1$,
$R_k(x)=\Pr_x(n_k\ne n_{k-1})$ for $k>1$, and
\[
 T_k(x)=s_k\sum_n\zeta_{k-1}(x,n)
                      \sum_{n'}|\nabla_x\pi_k(x;n,n')|,
 \qquad U_k=R_k+T_k .
\]
Here $\zeta_0$ is the initial point mass. Write
$Y_q=q+[-24s_k,24s_k]^d$ for $q\in\PP_k$.

\begin{lemma}\label{weights}
The transitions can be chosen Lipschitz in $x$ with $U_k\le C_d$
almost everywhere and
\begin{align}
 \sum_{k,q}a_q\sum_{\substack{n\in\N\\ |n-\theta_q|>1/4}}
               \sup_{Y_q}\zeta_k(\cdot,n)&\le C_d V,\label{bad}\\
 \sum_{k,q}a_q\sum_{j\le k}2^{j-k}\esssup_{Y_q}U_j&\le C_d V .
 \label{cost}
\end{align}
Here and below $\sum_{k,q}$ ranges over $1\le k\le N$ and $q\in\PP_k$.
\end{lemma}

\begin{proof}
All spatial distances in this proof use the maximum norm.
For $z\in\PP_k$ choose a point $w$ of greatest mass $a_w$ within
$128s_k$ of $z$ on the same grid. Fix ties, put $\Theta_z=\theta_w$,
and choose $\nu_z\in\N$ within $\tau/16$ of $\Theta_z$. Set
\[
 e(q)=\max_{|z-q|_\infty\le80s_k}|\Theta_z-\theta_q|^2.
\]
We claim that
\begin{equation}\label{space}
 \sum_{k,q}a_q e(q)\le C_d V.
\end{equation}
For $k>11$ take a nearest grid point $p$ to $q$ at level $k-11$.
Each $w$ in the comparison lies within $208s_k$ of $q$ and
$a_w\ge a_q$. Both $\lambda_{pq}$ and $\lambda_{pw}$ are at least
$3^{-d}$ since $s_{k-11}=2048s_k$. The right side of \eqref{defect}
with $l=k$ bounds $c_d a_q e(q)$ by the triangle inequality.
Each $p$ is used a bounded number of times. Summing gives at most
$C_d\sum_{k>11}(A_k-A_{k-11})\le 11C_dV$. The first eleven levels
use $e\le4$.

At position $x$, select a grid point $z$ with probability $\phi_z(x)$
at level $k$. At the first level use label $\nu_z$. At later levels
replace the previous label $n$ by $\nu_z$ with probability
\[
 p(n,z)=\min\{1,\tau^{-2}(|n-\Theta_z|-\tau)_+^2\},
\]
and otherwise retain $n$. A positive replacement probability implies
$\nu_z\ne n$. Averaging in $z$ defines the transition rows. At most
$2^d$ hats are positive at a point, and their gradients are bounded
by $C_d/s_k$ almost everywhere. This gives the asserted Lipschitz
bounds and $U_k\le C_d$. If $e(q)\le(\tau/16)^2$ and $x\in Y_q$,
every possible label after this step lies within $2\tau+\tau/16$
of $\theta_q$, since a retained label must be within $2\tau$ of
$\Theta_z$. Thus \eqref{space} proves \eqref{bad}.

\smallskip\noindent\emph{Mass along refinement paths.}
Connect consecutive levels by the positive coefficients $\lambda$.
For a path $\xi=(q_1,\ldots,q_k)$ set
\[
 b_\xi=a_{q_k}\prod_{i<k}\lambda_{q_iq_{i+1}},
 \qquad \theta_\xi=\theta_{q_k}.
\]
It suffices to keep the finitely many roots whose supports meet
$\supp\mu$ and their descendants. By the column sums, the masses of
paths ending at $q$ add up to $a_q$. The child vectors $b_\xi\theta_\xi$
sum to the parent vector. Their scalar masses may increase.

There is a measure $P$ on terminal paths with a starting level
$m\in\{1,\ldots,N\}$ such that
\begin{equation}\label{paths}
 \sum_{k,q}a_q f_k(q)=\int\sum_{k=m}^N f_k(q_k)\,dP
 \qquad(f_k\ge0).
\end{equation}
Indeed, start with the prescribed root masses. Distribute all existing
mass at a node proportionally to its child masses, retaining its starting
level. Fill the deficit at each child with mass starting at that level
and keeping the given path prefix. A zero sum of child masses requires
no distribution. Inductively the mass with each prefix $\xi$ and
$m\le k$ equals $b_\xi$ at level $k$. This proves \eqref{paths} and
$P(\mathrm{all})=A_N\le V$.

Mark every root. Mark a descendant for the first time its direction
differs by more than $\tau/8$ from the last marked direction on the
path, and repeat. The sum of all marked masses is at most $C_d V$.
Indeed, below a marked nonterminal node stop each branch at its next
mark or at level $N$. The stopped vectors sum to the starting vector.
As in \eqref{defect}, the increase in scalar mass dominates
$\tau^2/128$ times the mass of the newly marked nodes. Summing cancels
all internal marked masses, leaving at most $A_N$ on the upper side
of this estimate. The roots themselves cost at most $V$.

Let $y=q_N$. Then $|q_j-y|_\infty<s_j$. Run the label process at $y$.
Starting at $m$, single out the marked levels and those where
$e(q_k)>(\tau/16)^2$. In each intervening string, all possible
$\Theta_z$ lie within $\tau/8+\tau/16$ of the same marked direction.
After one replacement the new label lies within $\tau$ of every
subsequent choice in the string. There can be at most one replacement
there. Taking expectations and integrating, using the prefix property
for the marks and \eqref{space} for the other exceptional levels, gives
\begin{equation}\label{pathcost}
 \int\sum_{j=m}^N c_j\,dP\le C_dV,\qquad c_j=R_j(y)+e(q_j).
\end{equation}

\smallskip\noindent\emph{From a path endpoint to its neighborhood.}
Fix $k$, $x\in Y_{q_k}$, and $l\le k$. Then $|x-y|_\infty\le25s_k$.
All hats active at $x$ or $y$ at level $l$ have centers within
$80s_l$ of $q_l$. For a row indexed by $n$ put
$p_l(y,n)=\sum_z\phi_z(y)p(n,z)$, with value one at the first level.
Since $\sqrt{p(n,z)}$ is $\tau^{-1}$-Lipschitz as a function of
$\Theta_z$, each active replacement probability is at most
$C(p_l(y,n)+e(q_l))$. This follows by comparison with each choice at
$y$, squaring and averaging.

Write a row as the unit mass at $n$ plus
$\sum_z\phi_z p(n,z)(\delta_{\nu_z}-\delta_n)$, using the initial
state and probability one initially. The change probability at $x$
and $s_l$ times the sum of the absolute row derivatives at $x$ are
bounded by $C_d(p_l(y,n)+e(q_l))$ almost everywhere. The $\ell^1$
distance of the rows at $x,y$ has the same bound times $2^{l-k}$,
by the Lipschitz estimate on the union of their active hats.
Stochastic matrices contract $\ell^1$. Inserting the marginal at $y$
before comparing rows therefore gives, by iteration,
\[
 \|\zeta_j(x,\cdot)-\zeta_j(y,\cdot)\|_1
 \le C_d\sum_{l\le j}2^{l-k}c_l \qquad(j\le k).
\]
In the formula for $U_j(x)$ replace $\zeta_{j-1}(x,\cdot)$ by
$\zeta_{j-1}(y,\cdot)$. The uniformly bounded row costs control the
error by this last distance. The row estimates then yield
\[
 \esssup_{Y_{q_k}}U_j\le C_d\sum_{l\le j}2^{l-j}c_l .
\]
After multiplication by $2^{j-k}$ and summation in $j\le k$, the
coefficient of $c_l$ is at most $C_d(1+k-l)2^{l-k}$. Summing for
$k\ge m$ gives a bound by $C_d(1+\sum_{l=m}^N c_l)$, since $c_l\le5$
and the geometric weights have finite first moment. Integration in
\eqref{paths} and \eqref{pathcost} proves \eqref{cost}.
\end{proof}

\section{Cancellation and multiscale summation}\label{sum}
Take a finite family $\F$ and $g\in C_c^\infty(\R^d)$. In the preceding
notation let $\mu=\nabla g\,dx$, so $V=\|\nabla g\|_1$. Normalize the
largest radius to one and fix $0<r_0\le1$. Take $N$ minimal with
$s_N\le r_0$ and put
\[
 J_k=[s_k,2s_k]\cap[r_0,1],\qquad
 G_k=S_{J_k}g,\qquad F_{i,j}=\max_{i\le k\le j}G_k .
\]
In particular $2s_k\in J_{k-1}\cap J_k$ for $2\le k\le N$.
Let $H_k$ be the convolution of $g$ with a fixed smooth probability
density supported in the unit ball, dilated to scale $s_k$.
All these functions are compactly supported and Lipschitz.

\begin{proposition}\label{finite}
With constants independent of $r_0$ and the cardinality of $\F$,
\[
 \int_{\R^d}|\nabla F_{1,N}|\le C V .
\]
\end{proposition}

\subsection{Scalar cancellation}
Fix the finite set $\V$ consisting of the coordinate vectors and all
$\V_n$ for $n\in\N$. For each $v\in\V$ decompose $\mu_v=v\cdot\mu$
separately. For every $q\in\PP_k$ we have
\begin{equation}\label{decomp}
 \phi_q\mu_v=\rho_{q,v}+
 \sum_{l=k}^N\sum_{z\in\PP_l}\lambda_{qz}\beta_{z,v},
\end{equation}
where $\rho_{q,v}$ has one sign and mass $v\cdot m_q$, and
$\beta_{z,v}$ has zero mass and support in $\supp\phi_z$. Moreover,
\begin{equation}\label{cancel}
 \sum_{v\in\V}\sum_{l,z}\tv{\beta_{z,v}}\le C_d V.
\end{equation}
To see this, start with each $\phi_z\mu_v$ at the finest level.
Remove equal amounts of its positive and negative parts, taking
all of the smaller part and a proportional fraction of the larger.
Their signed difference is $\beta_{z,v}$, and what remains is
$\rho_{z,v}$. At a coarser point $q$, apply the same operation to
$\sum_{z\in\PP_{k+1}}\lambda_{qz}\rho_{z,v}$. Refinement gives
\eqref{decomp} by induction. At a coarse step,
\[
 \tv{\beta_{q,v}}+\tv{\rho_{q,v}}
 \le\sum_{z\in\PP_{k+1}}\lambda_{qz}\tv{\rho_{z,v}}.
\]
The inequality allows cancellation already in the sum of incoming
measures. At the last level the two norms add to $\tv{\phi_q\mu_v}$.
Summing by columns telescopes and proves \eqref{cancel}.

For $p\in\PP_k$ define
\[
 \mathcal R_p=\{q\in\PP_k:|p-q|_\infty\le20s_k\},\quad
 D_p=\sum_{v\in\V}\sum_{q\in\mathcal R_p}
 \sum_{l=k}^N 2^{(k-l)/2}\sum_{z\in\PP_l}
             \lambda_{qz}\tv{\beta_{z,v}}.
\]
By bounded overlap, the column sums and a geometric series,
\begin{equation}\label{totalD}
 \sum_{k,p}D_p\le C_d V .
\end{equation}
The hats indexed by $\mathcal R_p$ sum to one throughout
$Q_p+(-10s_k,10s_k)^d$. If $|n-\theta_q|\le1/4$, then
$v\cdot\theta_q\ge1-\sqrt2/4>0$ for $v\in\V_n$.
Thus the corresponding remainders in \eqref{decomp} are nonnegative.
Count the other remainders as errors of relative size one, and the
terms with $\beta_{z,v}$ as errors of relative size $s_l/s_k$.
Lemma~\ref{drop} gives, with $\gamma=\eta_d$,
\begin{align}
 E_k(n)&=|\nabla G_k|\one_{\{n\cdot\nabla G_k\le\gamma|\nabla G_k|\}},
 \notag\\
 \int_{Q_p} E_k(n)&\le C\left(D_p+
       \sum_{\substack{q\in\mathcal R_p\\|n-\theta_q|>1/4}}a_q\right).
 \label{charge}
\end{align}

\subsection{Oscillation at smaller scales}
Let $v_k(x)$ denote the diameter of the set of values
$\{G_l(x),H_l(x),W_l(x):k\le l\le N\}$, where $W_l=S_{\{2s_l\}}g$ is the supremum at the upper endpoint of $J_l$.

\begin{lemma}\label{osc}
For $p\in\PP_k$,
\begin{equation}\label{oscest}
 \int_{Q_p}\big(|\nabla H_k|+s_k^{-1}v_k\big)
 \le C\left(D_p+\sum_{q\in\mathcal R_p}a_q\right).
\end{equation}
\end{lemma}
\begin{proof}
For the first term convolve \eqref{decomp} in each coordinate direction
with the smooth density at scale $s_k$. The one-sign terms cost their
total variations. For each zero-mass term subtract a translate of the
density centered at a point of its support. The $L^1$ translation bound
for the density gives a factor at most $C s_l/s_k$.

For the second term rescale to $s_k=1$. Write $U=Q_p+[-4,4]^d$ and
choose a smooth probability density $\psi$ inside $Q_p$ by translation
of a fixed bump. Put $c=\int g\psi$. Integrating $g(x)-g(z)$ along
the segment from $z$ to $x$ and changing variables $y=x+t(z-x)$ gives
for $x\in U$
\[
 g(x)-c=\int K(x,y)\cdot\nabla g(y)\,dy,\quad
 K(x,y)=(x-y)\int_0^1t^{-d-1}\psi\big(x+(y-x)/t\big)\,dt .
\]
The kernel vanishes for $y$ outside the closure of $U$. On its support
$t\gtrsim|x-y|$ in the defining integral, whence
\[
 |K(x,y)|\lesssim |x-y|^{1-d},\qquad
 |\nabla_y K(x,y)|\lesssim |x-y|^{-d}.
\]
For $p_*=d/(d-1/2)>1$ these imply
\begin{equation}\label{potential}
 \|K(\cdot,y)\|_{L^{p_*}(U)}\lesssim1,\qquad
 \|K(\cdot,y)-K(\cdot,y')\|_{L^{p_*}(U)}
       \lesssim |y-y'|^{1/2}.
\end{equation}
Indeed, for $h=|y-y'|\le1$ the size estimate in the two balls of
radius $2h$ gives $O(h^{1-d+d/p_*})$. Outside them the derivative
estimate gives $O(h(\int_{2h}^\infty r^{d-1-dp_*}\,dr)^{1/p_*})$.
Both exponents are $1/2$. For $h>1$ use the first bound.

Insert the coordinate decompositions \eqref{decomp} into the
representation for $g-c$. Minkowski's inequality and \eqref{potential},
subtracting a fixed kernel value on each zero-mass support, give
\[
 \|g-c\|_{L^{p_*}(U)}\lesssim D_p+\sum_{q\in\mathcal R_p}a_q .
\]
For $x\in Q_p$, all samples at levels $l\ge k$ lie in $U$.
After subtracting $c$, each average is controlled in absolute value
by $C M_0(\one_U|g-c|)(x)$. The strong $(p_*,p_*)$ maximal inequality
and H\"older's inequality on the unit cube prove the assertion.
Rescaling gives the factor $s_k^{-1}$ in \eqref{oscest}.
\end{proof}

\subsection{Integration over constant directions}
Apply Lemma~\ref{weights} to $\mu$. Equations \eqref{charge} and
\eqref{oscest} imply
\begin{align}
 \int\sum_{k,n}\zeta_k(x,n)E_k(n)(x)\,dx&\le CV,\label{weighted1}\\
 \int\sum_k\left(R_k|\nabla H_k|+
    s_k^{-1}v_k\sum_{l\le k}2^{l-k}T_l\right)dx&\le CV.\label{weighted2}
\end{align}
Indeed, terms involving $D_p$ use \eqref{totalD} and boundedness
of the weights. For $q\in\mathcal R_p$ we have $Q_p\subset Y_q$.
Bound each weight by its supremum there, sum over the bounded number
of such $p$ for each $q$, and use \eqref{bad} and \eqref{cost}.

\begin{proof}[Proof of Proposition~\ref{finite}]
At a point of simultaneous differentiability of all the finite maxima
and their components, a maximizing component has the gradient of
the maximum. This follows by differentiating their nonnegative
difference at a zero. Split a history into maximal intervals $[i,j]$
on which its label is constant. On each such interval,
\[
 \gamma|\nabla F_{i,j}|\le n_i\cdot\nabla F_{i,j}
                 +(1+\gamma)\sum_{k=i}^j E_k(n_i).
\]
Indeed, use the maximizing component and distinguish the two cases
in the definition of $E_k$. At least one interval realizes the full
maximum. Summing the inequalities therefore bounds
$\gamma|\nabla F_{1,N}|$. Take the expectation at $x$ and integrate.
The error terms are bounded by \eqref{weighted1}.

For the signed terms write
\[
 F_{i,j}=H_i+\sum_{k=i}^j Z_{i,k},\qquad
 Z_{i,i}=G_i-H_i,\qquad
 Z_{i,k}=F_{i,k}-F_{i,k-1}\quad(k>i).
\]
We have $|Z_{i,k}|\le v_k$ throughout. For $k=i$ this follows directly
from the definition. For $k>i$ the common radius $2s_k$ gives
$F_{i,k-1}\ge W_k$ and $G_k\ge W_k$, so
$0\le Z_{i,k}\le G_k-W_k\le v_k$. This is the only step that
requires neighboring bands to share an admissible radius.

The contribution of $H_i$ is bounded by $\int\sum_i R_i|\nabla H_i|$.
Let $b_{i,k,n}(x)$ be the probability that at time $k$ the current
constant interval began at $i$ and has label $n$. This event depends
only on the first $k$ steps. Integration by parts gives the remaining
contribution as
\begin{equation}\label{ibp}
 \sum_{k,i\le k,n}\int b_{i,k,n}\, n\cdot\nabla Z_{i,k}
 =-\sum_{k,i\le k,n}\int Z_{i,k}\, n\cdot\nabla b_{i,k,n}.
\end{equation}
The increments are compactly supported and all factors are Lipschitz.
Differentiate the product of transition probabilities for each
history of length $k$. For a derivative at level $l$, summing over
later steps gives one, and the earlier steps give $\zeta_{l-1}$.
Grouping histories by $(i,n)$ and taking absolute values yields
\[
 \sum_{i\le k,n}|\nabla b_{i,k,n}|
 \le \sum_{l\le k}s_l^{-1}T_l
 =s_k^{-1}\sum_{l\le k}2^{l-k}T_l .
\]
Thus \eqref{weighted2} bounds \eqref{ibp} and the baseline terms by
$CV$. This proves the proposition.
\end{proof}

\section{Variation bounds and Sobolev regularity}\label{limit}

\begin{proof}[Proof of Theorem~\ref{bv}]
Dilation in Proposition~\ref{finite} gives the variation estimate for
every compact radius interval $[a,b]\subset(0,\infty)$ and smooth
compactly supported $g$. To remove finiteness of $\F$, take a countable
dense set of spatial points. At each point choose parameters approaching
the supremum within $1/m$ for each positive integer $m$. Enumerate the
selected pairs and take increasing finite families. The resulting
suprema converge on the dense set and hence everywhere by the common
Lipschitz bound. They have a common compact support and uniform bound.
Lower semicontinuity of variation under local $L^1$ convergence applies.

For $g\in BV(\R^d)$ take $g_j\in C_c^\infty$ converging in $L^1$
with $\|\nabla g_j\|_1\to |Dg|(\R^d)$. Such a sequence follows by
cutoff and mollification, with cutoff error at most $C\|g\|_1/R$
at radius $R$. For $\inf I\ge a>0$,
\begin{equation}\label{lip}
 \|S_Ig_j-S_Ig\|_\infty\le Ba^{-d}\|g_j-g\|_1,\qquad
 \operatorname{Lip}(S_Ig)\le Ba^{-d}|Dg|(\R^d).
\end{equation}
The second estimate uses the $L^1$ translation inequality for $BV$.
Lower semicontinuity now proves the variation bound on compact
intervals for $g$. Exhaust any nonempty interval by increasing compact
subintervals, including a finite endpoint if required. Equation
\eqref{dom} gives local $L^1$ convergence by domination. This proves
\eqref{global}.

When $\sup I\le\ell(Q)/4$, the values on $Q$ use only $2Q$.
Let $m$ be the mean of $g$ on $3Q$ and choose a smooth cutoff
$\chi$ supported in $3Q$, equal to one on $2Q$, with $0\le\chi\le1$
and $|\nabla\chi|\lesssim\ell(Q)^{-1}$. On $Q$ we have
$S_Ig=m+S_I(\chi(g-m))$. By \eqref{global}, the product rule and the
$BV$ Poincar\'e inequality,
\[
 |DS_Ig|(Q)\lesssim |Dg|(3Q)+\ell(Q)^{-1}\int_{3Q}|g-m|
 \lesssim |Dg|(3Q).
\]

For compact $K$ write $K_h=\{x:\dist(x,K)\le h\}$. Split $I$ at $t>0$
into the portions below and above $t$, omitting empty portions.
The full supremum is their maximum. Use the lattice inequality
$|D\max(u,v)|\le |Du|+|Dv|$. Cover $K$ by doubles of the cubes of a
mesh of side $4t$ meeting $K$. Their triples have bounded overlap.
For small radii apply \eqref{local} on these doubles, and for large
radii apply \eqref{lip} directly on $K$. We obtain
\[
 |DS_Ig|(K)\le C|Dg|(K_{C_dt})+Bt^{-d}|Dg|(\R^d)|K|.
\]
For null compact sets let $t\downarrow0$. Inner regularity on a null
set carrying the singular derivative gives \eqref{singular}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ball}]
Set $\lambda=\max(1,\alpha)$ and use the pair
\[
 L=(\alpha/\lambda)\overline B(0,1),\qquad
 \kappa(u)=\lambda^d\omega_d^{-1}\one_{\{|u|<1/\lambda\}} .
\]
Radius $\lambda r$ in \eqref{signed} gives precisely the averages
in $M_\alpha f$ at radius $r$ with $g=|f|$. A ball of radius $\rho$
satisfies \eqref{segment} with $\delta=2\rho\eta_d$ by expanding the
squared distance to the center. All structural parameters are uniform
for $\alpha\in[a,A]$. Now $|D|f||\le|Df|$, and \eqref{singular}
excludes singular derivatives for Sobolev inputs. This proves both
assertions.
\end{proof}

Write $M_{\alpha,I}$ for the restriction to radii in $I$. We record
the local estimate in the original variables. For $\alpha\in[a,A]$
and $f\in W^{1,1}$,
\begin{equation}\label{small}
 \int_Q|\nabla M_{\alpha,(0,t]}f|\le C\int_{3Q}|\nabla f|,
 \qquad 0<t\le c_0\ell(Q),\quad c_0=(4\max(1,A))^{-1}.
\end{equation}

\section{Joint continuity at the endpoint}\label{joint}
We prove Theorem~\ref{cont}. Fix $0<a\le\alpha,\alpha_j\le A$ and write
\[
 g_j=|f_j|,\qquad g=|f|,\qquad
 u_j=M_{\alpha_j}g_j,\qquad u=M_\alpha g .
\]
The chain rule gives $g_j\to g$ in $W^{1,1}$. Indeed the term involving
$\nabla f_j-\nabla f$ tends to zero in $L^1$, while the difference of
the sign factors times $\nabla f$ tends to zero by dominated convergence
along any almost everywhere converging subsequence of the inputs,
using $\nabla f=0$ almost everywhere on $\{f=0\}$.

We use three consequences of the freedom to move a center. At contact
with the input, the gradient vanishes. Away from contact, a small
ball giving a sufficiently large average lies at a controlled scale
relative to an exceptional open set. At infinity, optimality with
respect to both the center and the radius gives a decay estimate.
These steps address the local and tail issues in endpoint continuity
discussed for centered averages in \cite[Section~10]{L}.

\subsection{Values and almost everywhere convergence of gradients}
The inequalities
\[
 |M_\beta h-M_\beta k|\le M_A(h-k),\qquad
 M_A h\le(1+A)^d M_0 h\quad(0\le\beta\le A)
\]
and the Sobolev embedding reduce $L^{q_d}$ convergence of the values
to aperture convergence for a fixed smooth compactly supported input.
Write the centers as $x+\beta r z$, $|z|\le1$. On a compact interval
of positive radii, continuity in $(\beta,r,z)$ gives convergence of
the suprema for each $x$. At small radii the averages tend uniformly
to the absolute value of the input, and at large radii they tend
uniformly to zero by the $L^1$ bound. Dominated convergence with
majorant $2M_A h$ proves the claim.

From an arbitrary subsequence extract a further one on which
$u_j\to u$, $g_j\to g$, $\nabla g_j\to\nabla g$ and
\begin{equation}\label{maxerr}
 M_0(g_j-g)+M_0(|\nabla g_j-\nabla g|)\longrightarrow0
 \quad\text{almost everywhere}.
\end{equation}
The last assertion uses weak type $(1,1)$. Work at common Lebesgue
points and points of approximate differentiability for the countably
many functions involved, taking the actual supremum representatives
at points where they agree with their precise values.

For $h\in W^{1,1}$ the function $(c,r)\mapsto A_r h(c)$ is $C^1$
for $r>0$, with
\begin{equation}\label{differentiate}
 \nabla_c A_r h(c)=A_r(\nabla h)(c),\qquad
 \partial_r A_r h(c)=\omega_d^{-1}\int_{B(0,1)}
                   \nabla h(c+ry)\cdot y\,dy.
\end{equation}
Smooth approximation proves both formulas, since on $r\ge t>0$
the errors in values and derivatives are bounded by $C_dt^{-d}$
times the $W^{1,1}$ error. At a maximizing pair $(r,z)$ the approximate
gradient of the supremum equals the gradient of the fixed-parameter
function $x\mapsto A_r h(x+\beta r z)$. Indeed the difference has a
minimum of zero, and a nonzero approximate differential would give a
negative difference on a set of positive density. This argument works
simultaneously for all maximizing pairs at the given point.

On the contact set $\{u=g\}$ we have
\begin{equation}\label{contact}
 \nabla u=\nabla g=0\quad\text{almost everywhere}.
\end{equation}
The first equality follows by locality. For the second, at almost
every $x$ the mean absolute error in the first-order expansion of
$g$ on $B(x,(1+A)r)$ is $o(r)$. This is the $L^1$ differentiability
property of Sobolev functions, which also follows by applying
Poincar\'e to the affine remainder and telescoping its means on
concentric dyadic balls at Lebesgue points of $\nabla g$. Hence
\[
 A_r g(x+\alpha r z)=g(x)+\alpha r z\cdot\nabla g(x)+o(r),
 \qquad |z|\le1,
\]
uniformly in $z$. If $\nabla g(x)\ne0$, choosing $z$ along this
gradient contradicts contact. The same reasoning applies to every $j$.

We now claim that on the extracted subsequence
\begin{equation}\label{ae}
 \nabla u_j\longrightarrow\nabla u \quad\text{almost everywhere}.
\end{equation}
At a fixed good point, any subsequence of contact indices gives
contact in the limit and thus gradient convergence by \eqref{contact}.
For indices with $u_j(x)>g_j(x)$ a maximizing pair $(r_j,z_j)$ exists,
since the limiting values at zero and infinity are $g_j(x)$ and zero.
Pass further so that $r_j\to r\in[0,\infty]$ and $z_j\to z$.
For $0<r<\infty$, \eqref{differentiate} and strong input convergence
give a maximizing pair for $u$ and convergence of gradients. If
$r=\infty$, both averages of the inputs and of their gradients tend
to zero. Then $u(x)=0$ and $\nabla u(x)=0$ almost everywhere on this
level set. If $r=0$, \eqref{maxerr} allows us to replace the moving
inputs and gradients by $g,\nabla g$ at a cost tending to zero.
Lebesgue differentiation gives $u(x)=g(x)$ and convergence to
$\nabla g(x)=\nabla u(x)$. This exhausts all subsequences and proves
\eqref{ae}.

\subsection{Excluding local concentration}
The positive measures $\nu_j=|\nabla u_j-\nabla u|\,dx$ have uniformly
bounded mass by Theorem~\ref{ball}. Pass to a further subsequence
converging weakly against compactly supported continuous functions
to a measure $\nu$. For $t>0$ put
\[
 S_{j,t}=M_{\alpha_j,(0,t]}g_j,\qquad
 H_{j,t}=M_{\alpha_j,[t,\infty)}g_j,\qquad
 E_{j,t}=\{u_j>H_{j,t}\}.
\]
For fixed $t$, the functions $H_{j,t}$ are uniformly Lipschitz by
\eqref{lip} and the ball normalization. On $E_{j,t}^c$ their gradients
agree almost everywhere with $\nabla u_j$. Thus \eqref{ae} and
dominated convergence give $\nu_j(K\setminus E_{j,t})\to0$ for each
compact $K$. On $E_{j,t}$ we have almost everywhere
\begin{equation}\label{min}
 |\nabla u_j-\nabla u|\le |\nabla S_{j,t}|+
       \min\{|\nabla u_j-\nabla u|,|\nabla u|\}.
\end{equation}
The integral of the minimum tends to zero by \eqref{ae}.

Test the weak limit with a continuous cutoff between zero and one,
equal to one on $K$ and supported in $K_t$. Cover $K_t$ by doubled
mesh cubes of side comparable to $t/c_0$ with bounded overlap of their
triples. Equations \eqref{min} and \eqref{small} give
\[
 \nu(K)\le C\limsup_j\int_{K_{C't}}|\nabla g_j|
         =C\int_{K_{C't}}|\nabla g|.
\]
Letting $t\downarrow0$ proves $\nu\le C|\nabla g|\,dx$. In particular
$\nu$ vanishes on the contact set by \eqref{contact}.

It remains to compute the density of $\nu$ at almost every $x_0$
with $u(x_0)>g(x_0)$. Choose such a point of differentiation for
$\nu$, $g$ and $|\nabla g|$. Write $m=g(x_0)$ and choose $\eps>0$
and a fixed pair $(r,z)$ with
$A_r g(x_0+\alpha r z)>m+3\eps$. For every sufficiently small open
cube $Q$ centered at $x_0$ and all large $j$,
\begin{equation}\label{gap}
 u_j(y)>m+2\eps\qquad (y\in Q).
\end{equation}
This follows by continuity of the chosen average and the uniform
$L^1$ approximation bound at fixed radius. Fix $Q$ and put
$t=c_0\ell(Q)$. Every candidate ball at $y\in Q$ of radius at most
$t$ lies inside $3Q$.

For a large fixed $L$ define
\[
 b_j=\one_{3Q}|g_j-m|,\qquad
 O_j=\{M_0 b_j>\eps/(L+A+2)^d\}.
\]
If an admissible average of radius $r'\le t$ at $y\in Q$ exceeds
$m+\eps$, then
\begin{equation}\label{deep}
 B(y,Lr')\subset O_j .
\end{equation}
Indeed a ball of radius $(L+A+2)r'$ centered at any point of
$B(y,Lr')$ contains the entire averaging ball. Weak type $(1,1)$
and convergence of $g_j$ give
\begin{equation}\label{smallO}
 \limsup_j |O_j|\le C_{d,L,A}\eps^{-1}\int_{3Q}|g-m|
                 =o(|Q|)\quad(\ell(Q)\downarrow0).
\end{equation}

Take a Whitney decomposition of $O_j$ by cubes $P$ with disjoint
interiors, $3P\subset O_j$, bounded overlap of the triples and
$\dist(y,O_j^c)\le C_d\ell(P)$ on $P$. These properties follow, for
example, by taking maximal dyadic cubes with $10P\subset O_j$.
Failure for the parent gives the upper distance bound, while on
$3P$ the distance to the complement is comparable to $\ell(P)$,
which gives bounded overlap. Choose $L$ so large that $C_d/L\le c_0$.
At $y\in Q\cap E_{j,t}$, every sufficiently good approximating
average has radius below $t$ and value above $m+\eps$ by \eqref{gap}.
By \eqref{deep} we have $y\in O_j$ and, for $y\in P$, all such radii
are at most $c_0\ell(P)$. Hence $u_j$ agrees there with
$M_{\alpha_j,(0,c_0\ell(P)]}g_j$.

For sufficiently small $Q$ and then large $j$, \eqref{smallO} ensures
that every Whitney cube meeting $Q$ has side less than $\ell(Q)/4$,
so its triple lies in $3Q$. Locality, \eqref{small} and bounded overlap
give
\[
 \int_{Q\cap E_{j,t}}|\nabla u_j|
 \le C\int_{O_j\cap3Q}|\nabla g_j|.
\]
The upper limit of the right side is $o(|Q|)$. Indeed one may replace
$\nabla g_j$ by $\nabla g$ at a vanishing $L^1$ cost for fixed $Q$,
then subtract $|\nabla g(x_0)|$ from $|\nabla g|$ and use
\eqref{smallO} and differentiation. Using the minimum in \eqref{min}
and the vanishing contribution on $E_{j,t}^c$, we conclude that
$\nu(Q)\le\liminf_j\nu_j(Q)=o(|Q|)$. Thus $\nu=0$. Testing with
cutoffs equal to one on compact sets proves local $L^1$ convergence
of the gradients along this subsequence.

\subsection{Control at infinity}
At a point of strict inequality take a maximizing pair $(r,z)$ and
write $p=\nabla u_j(x)$, $c=x+\alpha_j r z$. If $p\ne0$, optimality
over the closed ball of centers yields $z=p/|p|$. Indeed the derivative
towards any other admissible center is nonpositive. Varying $r$ with
$z$ fixed and using \eqref{differentiate} gives
\[
 0=\partial_r A_r g_j(c)+\alpha_j|p|,
\]
where the partial derivative holds $c$ fixed. Since $g_j\ge0$,
$r^d A_r g_j(c)$ is nondecreasing at fixed $c$, and therefore
\[
 |p|\le \frac{d}{a r}u_j(x).
\]
For any fixed $\sigma>0$, a maximizing radius $r\ge\sigma|x|$
thus gives $|p|\le C_\sigma |x|^{-d-1}\|g_j\|_1$.
Contact points have zero gradient almost everywhere.

For the remaining points of $2^m R<|x|\le2^{m+1}R$, $m\ge0$, cover
the annulus by grid cubes of side $\lambda 2^mR$ meeting it, with
$\lambda=1/(16\sqrt d)$. Their triples lie in
$\{2^{m-1}R<|x|<2^{m+2}R\}$ and have bounded overlap over all $m$.
Choose $\sigma=c_0\lambda/2$. A maximizing radius smaller than
$\sigma|x|$ gives equality with the maximal function restricted to
radii at most $c_0\lambda 2^mR$. Apply locality and \eqref{small}
on each cube. Integrating the preceding large-radius bound separately
gives
\begin{equation}\label{tails}
 \int_{|x|>R}|\nabla u_j|
 \le C\left(R^{-1}\|g_j\|_1+
              \int_{|x|>R/2}|\nabla g_j|\right).
\end{equation}
Strong convergence of the inputs makes these tails uniformly small.
Together with local convergence this gives global $L^1$ convergence
on the extracted subsequence. Every original subsequence admits such
a further subsequence, proving Theorem~\ref{cont}.

\section{Further applications}\label{apps}

\subsection{Rotations of a convex body}
Let $K$ be a fixed compact convex body with nonempty interior and
$C^1$ boundary. Denote by $\mathcal B_K$ all translates of positive
dilates of rotations of $K$. Define
\[
 \mathcal M_K f(x)=\sup_{\substack{E\in\mathcal B_K\\x\in E}}
                 \frac1{|E|}\int_E|f|.
\]
Then $|D\mathcal M_K f|\big(\R^d\big)\le C_{d,K}|Df|(\R^d)$ for
$BV$ inputs, and $\|\nabla\mathcal M_K f\|_1\le C_{d,K}\|\nabla f\|_1$
for Sobolev inputs.

Indeed, translate and rescale $K$ into the unit ball. Take all its
rotations $L$ and $\kappa=\one_L/|L|$ in Theorem~\ref{bv}.
To check \eqref{segment}, undo the rotation. If there were no common
length, compactness would give $b_i\to b$ on $\partial K$ and
$w_i\to w$ with $N_K(b)\cdot w\le-\eta_d$, but with admissible lengths
tending to zero. The local $C^1$ graph puts $b-tw$ strictly inside $K$
for some $t>0$. Then $b_i-tw_i$ is also inside for large $i$, and
convexity supplies the full segment, a contradiction. In particular
flat pieces of the boundary are allowed.

\subsection{Averages over measurable portions of balls}
For $0<\eps\le1$ set
\[
 \mathcal A_\eps f(x)=
 \sup_{\substack{x\in B(c,r),\ E\subset B(c,r)\\
                   E\ {\rm measurable},\ |E|\ge\eps |B(c,r)|}}
 \frac1{|E|}\int_E|f|.
\]
Take $L$ to be the closed unit ball and use all densities
$\one_F/|F|$ for measurable $F\subset B(0,1)$ of measure at least
$\eps\omega_d$. Translation continuity again permits closed center
constraints. The structural bound is $B=(\eps\omega_d)^{-1}$.
Theorem~\ref{bv} gives the same two derivative estimates as above
with constants depending only on $d,\eps$. Here the set carrying
the average may omit the test point entirely. The ordering used in
Lemma~\ref{drop} comes from the ambient ball and requires no regularity
of the boundary of $E$.

\subsection{Geometric limits of the argument}
As $\alpha$ decreases to zero the interior ball used to perturb the
center shrinks, and the common segment length in \eqref{segment}
also tends to zero. Our proof gives no bound uniform in that limit.
At a corner, knowing one supporting normal does not suffice to place
a segment inside the body. For example, at the origin of $[0,1]^2$
the inward supporting normal $(1,0)$ pairs positively with $(1,-1)$,
yet the latter direction leaves the square immediately. Finally,
\eqref{singular} controls the singular derivative for general $BV$
inputs without asserting that it vanishes.

\Needspace{6\baselineskip}
\section*{AI disclosure and author responsibility}
Artificial intelligence tools were used in the mathematical research and
preparation of this manuscript. The authors take full responsibility for
the mathematical content, correctness, and originality of the work.

\par\noindent\textit{Lean 4 source.} \href{https://github.com/alizeisnotalice/PTZ-Lean/tree/084c94d8892cf2afff008c6cd15c1acab53069c9/Papers/endpoint-sobolev-regularity-of-the-uncentered-hardy-littlewood-maximal-operator}{Paper-specific Lean 4 repository (fixed commit).}\par

\Needspace{5\baselineskip}
\bigskip
\noindent
\begingroup
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l@{\qquad}l@{}}
\textsc{Yibo Peng} & \href{mailto:3855410249@qq.com}{\nolinkurl{3855410249@qq.com}} \\
\textsc{Haotian Tang} & \href{mailto:77552828@qq.com}{\nolinkurl{77552828@qq.com}} \\
\textsc{Zhihao Zheng} & \href{mailto:guanerzhishuigao@gmail.com}{\nolinkurl{guanerzhishuigao@gmail.com}}
\end{tabular}
\endgroup
\par
\end{document}